\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{thmtools,thm-restate}
\usepackage{booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}

\definecolor{linkblue}{rgb}{0.10,0.20,0.55}
\definecolor{citegreen}{rgb}{0.00,0.40,0.22}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,
            urlcolor=linkblue,breaklinks=true,bookmarksnumbered=true,
            hypertexnames=false]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{openproblem}{Open Problem}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{openproblem}{Open Problem}{Open Problems}
\crefname{problem}{Problem}{Problems}
\numberwithin{equation}{section}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\polylog}{polylog}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\tmm}{\tau_{\mathrm{mm}}}
\newcommand{\tmv}{\tau_{\mathrm{mv}}}
\DeclareMathOperator{\arccosh}{arccosh}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\arcsinh}{arcsinh}
\newcommand{\Sn}{\mathcal S_n}
\newcommand{\Deg}{D_\eps}
\newcommand{\Dp}{D^{+}_{\eps}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Lg}{L_\eps}

\hypersetup{pdftitle={Half the Squarings: Fast Matrix Multiplication and the Matrix Exponential},pdfauthor={Xiaoyu Li}}

\title{Half the Squarings:\\ Fast Matrix Multiplication and the Matrix Exponential}
\author{Xiaoyu Li\\[2pt]{\normalsize\href{mailto:xiaoyulics@gmail.com}{\texttt{xiaoyulics@gmail.com}}}}
\date{January 2027}

\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{empty}

\begin{abstract}
Scaling and squaring, the standard method for the matrix exponential,
computes $e^{-tA}$ from $e^{-2^{-s}tA}$ by $s\approx\log_2t$ squarings. We ask
how many matrix products the action $e^{-tA}b$ really needs, for a symmetric
$A$ with spectrum in $[0,1]$, when matrix--vector products are also
available. A \emph{product program} touches $A$ only through matrix products,
which cost $n^{\omega}$ with fast multiplication, and matrix--vector products,
which cost $n^2$; linear combinations are free, scalar coefficients may be
arbitrary functions of $A$ and $b$, and matrix inversion is not available. All
lower bounds are for this model with exact arithmetic. Without matrix products,
$\Deg(t)=\Theta(\sqrt{t\ln(1/\eps)})$ matrix--vector products are necessary
and sufficient for accuracy $\eps$, where $\Deg(t)$ is the approximate degree
of $e^{-t\lambda}$ on $[0,1]$. With $M$ matrix products we show that the
number lies between $\Deg(t)/2^M$ and
$(\sqrt{t\ln(8/\eps)}+\ln(8/\eps))/2^M+O(M\log(M/\eps))$ whenever
$2^M\le\frac23\sqrt{t/\ln(3/\eps)}$; the lower bound holds for every $M$, and
for adaptive programs in dimension $n>\Deg(t)$. Hence, with polylogarithmically
many matrix--vector products, $\tfrac12\log_2t\pm O(\log\log(t/\eps))$ matrix
products are necessary and sufficient for the action, half the squarings of
scaling and squaring. The same holds for powers $P^sb$ of a positive
semidefinite contraction, where repeated squaring spends $\log_2s$ products.
The construction never squares an exponential. Writing $e^{-tA}=f(I-2A)$, the
Chebyshev coefficients of $f$ form a Skellam distribution. The program
evaluates a short Chebyshev series in $T_{2^M}(I-2A)$, which samples this
distribution on a lattice of spacing $2^M$, and removes the $2^M-1$ spectral
images with $M$ filters of degree $O(\log(M/\eps))$ applied at the dyadic
levels $T_{2^i}(I-2A)$, as in multistage interpolation in signal processing.
By contrast, a polynomial in $e^{-TA}$ needs degree about
$\sqrt{t\ln(1/\eps)/T}$, so each squaring of the exponential lowers this
degree bound only by $\sqrt2$. For the oscillatory $\cos(tA)b$, programs with
polylogarithmically many matrix--vector products need
$\log_2t-O(\log\log t)$ matrix products, and the double-angle recurrence
attains this up to an additive $O(\sqrt{\log(t/\eps)})$. With $\omega=9/4$,
the optimal cost of an oblivious program for $t=n^{\gamma}$ and polynomially
small $\eps$ is $n^{2+\min\{\gamma/2,1/4\}+o(1)}$, the same as for a linear
system with condition number $n^{\gamma}$.
\end{abstract}

\newpage
\thispagestyle{empty}
\tableofcontents
\newpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

The matrix exponential is usually computed by scaling and
squaring~\cite{molervanloan,higham05}: approximate $e^{-2^{-s}tA}$ by a
polynomial or rational function of low degree, then square the result $s$
times. Implementations fix the degree of the approximant, so the scaled matrix
has norm $O(1)$ and $s=\log_2t-O(1)$ for a matrix of norm one; in Higham's
method, tuned to double precision, $s=\lceil\log_2(\|tA\|_1/\theta_{13})\rceil$
with $\theta_{13}\approx5.37$~\cite{higham05}. Every squaring is a matrix product,
and with fast multiplication a product costs $n^{\omega+o(1)}$ operations,
where the exponent is now known to be $\omega=9/4$~\cite{square}. Applications
often need only the action $e^{-tA}b$ of the heat semigroup on a vector: heat
kernels and diffusion on graphs, heat-kernel PageRank, exponential
integrators, imaginary-time evolution. Krylov and Chebyshev methods compute
the action with matrix--vector products alone, about $\sqrt{t\ln(1/\eps)}$ of
them~\cite{hochbrucklubich,sachdevavishnoi,aggarwalalman}, because that is the
approximate degree of $e^{-t\lambda}$ on $[0,1]$.

The two resources can be mixed. A matrix product doubles the degree of the
polynomials in $A$ that a program can form, and a matrix--vector product adds
to it; degree accounting~\cite{li27} then shows that a program with $M$ matrix
products and $V$ matrix--vector products needs $V2^M\ge\Deg(t)$, the
approximate degree. With polylogarithmically many matrix--vector products
this forces only $\frac12\log_2t-O(\log\log(t/\eps))$ products, half of what
scaling and squaring spends when it is used to compute the action. This paper
shows that the gap is real: for the action, half the squarings suffice.

A product can double the degree in two ways. It can multiply two polynomials,
as scaling and squaring does with the semigroup law
$e^{-tA}=(e^{-tA/2})^2$, or it can compose with $T_2(y)=2y^2-1$, as in
$T_{2k}=T_k\circ T_2$. For the heat kernel the first way is weak. The degree of
$e^{-t\lambda}$ grows like $\sqrt t$, so doubling the time $t$ raises the
degree only by $\sqrt2$. Accordingly, a polynomial in the exact matrix
$e^{-TA}$ that approximates $e^{-tA}$ needs degree about
$\sqrt{t\ln(1/\eps)/T}$, and each further squaring lowers this lower bound by
only $\sqrt2$ (\cref{prop:squaring}). The second
way folds the spectrum. A polynomial in $T_{2^M}(I-2A)$ sees the Chebyshev
coefficients of $e^{-tA}$ only on the lattice $2^M\mathbb Z$, and a
sampling argument recovers the function from these samples with a loss of
only $O(M\log(M/\eps))$ matrix--vector products, as long as the lattice spacing
$2^M$ stays below about $\sqrt{t/\ln(1/\eps)}$. For the oscillatory
$\cos(tA)$ the roles reverse: the degree grows like $t$, and the double-angle
recurrence, which is squaring, is already optimal up to lower-order terms.

\subsection{The Problem}\label{sec:problem}

\paragraph{Instances and accuracy.}
For $n\ge1$ let $\Sn$ be the set of symmetric matrices
$A\in\mathbb R^{n\times n}$ whose eigenvalues lie in $[0,1]$. An
\emph{instance} is a pair $(A,b)$ with $A\in\Sn$ and $b\in\mathbb R^n$. For
$t>0$ and $0<\eps<1$, a vector $x$ is an \emph{$\eps$-approximation} of
$e^{-tA}b$ if
\[
 \|x-e^{-tA}b\|\le\eps\,\|b\| ,
\]
with the Euclidean norm. A positive semidefinite matrix with known bound
$\|A\|\le\Lambda$ reduces to this class by replacing $A$ by $A/\Lambda$ and
$t$ by $t\Lambda$.

\paragraph{Programs and costs.}
We use the product programs of~\cite{li27} (\cref{def:program}). A program
receives an instance $(A,b)$, keeps a list of matrices, initially $I$ and
$A$, and a list of vectors, initially $b$, and repeatedly appends one of the
following:
\begin{enumerate}[(i)]
\item a linear combination of listed matrices, or of listed vectors, at no
  cost;
\item the product $PQ$ of two listed matrices, a \emph{matrix product}, at
  cost $\tmm$;
\item the product $Pv$ of a listed matrix and a listed vector, a
  \emph{matrix--vector product}, at cost $\tmv$.
\end{enumerate}
The output is a listed vector. Arithmetic is exact, coefficients are real,
and computing them is free. We write $M$ and $V$ for the numbers of matrix
products and matrix--vector products, $\mu=\tmm/\tmv$, and charge a program
$M\tmm+V\tmv$; an adaptive program is charged its largest cost over the
instances. With fast multiplication $\tmm=n^{\omega+o(1)}$ and
$\tmv=\Theta(n^2)$, so $\mu=n^{1/4+o(1)}$ for $\omega=9/4$. A program is
\emph{oblivious} if its instructions and coefficients depend only on $n$, $t$,
$\eps$, $\tmm$ and $\tmv$, and \emph{adaptive} if they may be arbitrary
functions of the instance; Lanczos methods are adaptive programs with $M=0$.
A program cannot invert a matrix or solve a linear system, read individual
entries, or draw random vectors; scalar coefficients, however they are
computed, are free. The first exclusion matters: with a linear solve, a
rational approximation of
$e^{-\lambda}$ of degree $O(\log(1/\eps))$ in $(1+t\lambda/k)^{-1}$ computes
$e^{-tA}b$ with one inversion, whose arithmetic cost $O(\tmm)$ does not
depend on $t$~\cite{bunchhopcroft,osv}. Our lower bounds are statements about
product programs with exact arithmetic, not about all algorithms.

\begin{problem}[The heat kernel with products]\label{prob:heat}
Let $n\ge1$, $t>0$, $0<\eps<1$, and let $M\ge0$ be an integer. Let
$V_n(M)=V_n(M;t,\eps)$ be the least $V$ such that some product program
returns an $\eps$-approximation of $e^{-tA}b$ for every instance with
$A\in\Sn$, using at most $M$ matrix products and at most $V$ matrix--vector
products on each. Let $C_n(t,\eps)$ be the least cost of a program that does
so. Determine $V_n(M)$ and $C_n$ for oblivious programs and for adaptive
programs.
\end{problem}

We write $V_n^{\rm obl}$, $C_n^{\rm obl}$ and $V_n^{\rm ad}$, $C_n^{\rm ad}$
for the two classes; $V_n^{\rm ad}\le V_n^{\rm obl}$ and
$C_n^{\rm ad}\le C_n^{\rm obl}$. An oblivious program computes $q(A)b$ for a
fixed polynomial $q$, and the scalar instances $A=\lambda I$ force
$|q(\lambda)-e^{-t\lambda}|\le\eps$ on $[0,1]$; oblivious quantities therefore
do not depend on $n$. The same questions make sense for the powers $P^sb$ of
a matrix $P\in\Sn$ and for the wave propagator $\cos(tA)b$; we treat both.

\paragraph{Conventions.}
Throughout, $0<\eps\le\frac14$ and $t\ge4\ln(1/\eps)$. For the upper bounds
the first condition loses nothing, since an $\eps$-approximation is also one
for every larger $\eps$; the lower bounds are stated for $\eps\le\frac14$. The
second condition defines the \emph{diffusive regime}. For $t<4\ln(1/\eps)$ the
degree of $e^{-t\lambda}$ is dominated by $\log(1/\eps)$ rather than by
$t$~\cite{aggarwalalman}, and we do not treat this regime. We write
\[
 \Lg=\ln(8/\eps),\qquad \Dp(t)=\sqrt{t\Lg}+\Lg ,
\]
and $n_M$ for the least odd integer at least $8\ln(3M/\eps)$, for $M\ge1$,
with $n_0=0$.

\subsection{Our Results}\label{sec:results}

Let $\Deg(t)$ be the least degree of a polynomial $p$ with
$\max_{\lambda\in[0,1]}|p(\lambda)-e^{-t\lambda}|\le\eps$. We show
(\cref{lem:heatdegree}) that
\begin{equation}\label{eq:degree}
 \tfrac14\sqrt{t\ln(1/\eps)}\ \le\
 \frac{\arccosh\frac{1-\eps}{2\eps}}{2\artanh\sqrt{\ln(1/\eps)/t}}
 \ \le\ \Deg(t)\ \le\ \lfloor\Dp(t)\rfloor .
\end{equation}
As $\eps\to0$ and $t/\ln(1/\eps)\to\infty$ the middle expression and the
upper bound are $(\frac12+o(1))\sqrt{t\ln(1/\eps)}$ and
$(1+o(1))\sqrt{t\ln(1/\eps)}$.
Aggarwal and Alman determine the truth: $\Deg(t)=(1+o(1))\sqrt{t\ln(1/\eps)}$
when $\ln(1/\eps)=o(t)$ and $t\le\eps^{-o(1)}$~\cite[Theorem~1.2]{aggarwalalman}.
The middle expression is the Chebyshev-growth argument
of~\cite[Lemma~4.6]{aggarwalalman}, which they use for $t\ge\eps^{-\Omega(1)}$;
we apply it for all $t\ge4\ln(1/\eps)$, in a form that parallels the linear-systems bound of~\cite{li27}: the heat
kernel at time $t$ behaves like a linear system with condition number
$t/\ln(1/\eps)$.

\begin{restatable}[Exchange rate for the heat kernel]{theorem}{ThmRate}\label{thm:rate}
Let $0<\eps\le\frac14$ and $t\ge4\ln(1/\eps)$.
\begin{enumerate}[(a)]
\item If a product program with $M$ matrix products and $V$ matrix--vector
  products returns an $\eps$-approximation of $e^{-tA}b$ for every instance
  with $A\in\Sn$, then $V\cdot2^M\ge\Deg(t)$. This holds for oblivious programs
  in every dimension, and for adaptive programs whenever $n\ge\Deg(t)+1$.
\item For $M=0$, and for every integer $M\ge1$ with
  $4^M\le4t/(9\ln(3/\eps))$, there is an oblivious program with $M$ matrix
  products and at most $\lceil\Dp(t)/2^M\rceil+Mn_M$ matrix--vector products
  that returns an $\eps$-approximation of $e^{-tA}b$ for every instance, in
  every dimension.
\end{enumerate}
In the notation of \cref{prob:heat}, for such $M$ and for $n\ge\Deg(t)+1$,
\[
 \frac{\Deg(t)}{2^M}\ \le\ V^{\rm ad}_n(M)\ \le\ V^{\rm obl}_n(M)\ \le\
 \Bigl\lceil\frac{\sqrt{t\Lg}+\Lg}{2^M}\Bigr\rceil+Mn_M ,
\]
with $n_M\le8\ln(3M/\eps)+2$ for $M\ge1$.
\end{restatable}

The lower bound holds for every $M$; the upper bound needs $2^M$ below
$\frac23\sqrt{t/\ln(3/\eps)}$. This limit of the construction is a Nyquist
condition: the Chebyshev coefficients of $e^{-tA}$ form a distribution of
standard deviation $\sqrt{t/2}$, and the program samples them on a lattice of
spacing $2^M$ (\cref{sec:overview}). In this range each matrix product halves
the main term of the upper bound, and the main terms of the two bounds differ
by the factor $\Dp(t)/\Deg(t)$. By \eqref{eq:degree} this factor is at most
$12$, and at most $2+o(1)$ as $\eps\to0$ and $t/\ln(1/\eps)\to\infty$. In the
regime of~\cite[Theorem~1.2]{aggarwalalman}, and as $\eps\to0$, it is $1+o(1)$,
because $\sqrt{t\Lg}=(1+o(1))\sqrt{t\ln(1/\eps)}$. Near the end of
the range the additive term $Mn_M$ dominates (\cref{tab:numbers}). The program is a fixed
polynomial in $A$ (\cref{thm:fold}); its matrices are the squarings
$Y_{i+1}=2Y_i^2-I$ of $Y_0=I-2A$, not powers of an exponential.

\begin{restatable}[Half the squarings]{corollary}{CorHalf}\label{cor:half}
Let $0<\eps\le\frac14$, $t\ge9\ln(3/\eps)$, and
$M^*=\bigl\lfloor\frac12\log_2\frac{4t}{9\ln(3/\eps)}\bigr\rfloor$.
\begin{enumerate}[(a)]
\item There is an oblivious program with $M^*$ matrix products and at most
  $4\Lg+1+M^*\bigl(8\ln(3M^*/\eps)+2\bigr)$ matrix--vector products that
  returns an $\eps$-approximation of $e^{-tA}b$ for every instance. Here
  $M^*\ge\frac12\log_2t-\frac12\log_2\ln(3/\eps)-1.59$.
\item Every program with at most $V$ matrix--vector products that does so uses
  at least $\log_2(\Deg(t)/V)\ge\frac12\log_2(t\ln(1/\eps))-2-\log_2V$ matrix
  products; for adaptive programs this requires $n\ge\Deg(t)+1$.
\end{enumerate}
\end{restatable}

With $V=O(\log t\cdot\log(\log t/\eps))$ matrix--vector products, the least
number of matrix products is therefore $\frac12\log_2t\pm O(\log\log(t/\eps))$.
Scaling and squaring with an approximant of fixed degree squares
$\log_2t-O(1)$ times. When a matrix product costs much more than
polylogarithmically many matrix--vector products, the program of
\cref{cor:half} therefore spends about half the arithmetic of scaling and
squaring, and \cref{cor:cost} shows that fewer products can be better still.
The comparison is not against the
vector algorithm of Al-Mohy and Higham~\cite{almohyhigham}, which uses no
matrix products and a number of matrix--vector products linear in $t$.

\paragraph{Cost under fast matrix multiplication.}
Optimizing $M$ in \cref{thm:rate} gives the least cost.

\begin{restatable}[Optimal cost]{corollary}{CorCost}\label{cor:cost}
Let $0<\eps\le\frac14$ and $t\ge4\ln(1/\eps)$, write $D=\Deg(t)$ and
$D^+=\Dp(t)$, and let $C^*$ be $C^{\rm obl}_n(t,\eps)$, or
$C^{\rm ad}_n(t,\eps)$ when $n\ge D+1$.
\begin{enumerate}[(i)]
\item If $\lceil D^+\rceil\le\mu+1$, then $D\,\tmv\le C^*\le\lceil D^+\rceil\tmv$.
\item If $\mu\ge5\Lg$ and $D\ge2\mu$, then, with
  $M_c=\lceil\log_2(D^+/\mu)\rceil$,
  \[
   \log_2\frac D\mu+0.91\ \le\ \frac{C^*}{\tmm}\ \le\
   \log_2\frac{D^+}\mu+2+\frac{1+M_cn_{M_c}}{\mu}.
  \]
\item If $t=n^{\gamma}$ for a constant $\gamma>0$, $n^{-O(1)}\le\eps\le\frac14$,
  $\tmm=n^{\omega+o(1)}$ and $\tmv=\Theta(n^2)$, then
  $C^{\rm obl}_n=n^{2+\min\{\gamma/2,\ \omega-2\}+o(1)}$, and for $\gamma<2$ the
  same holds for $C^{\rm ad}_n$.
\end{enumerate}
\end{restatable}

When $\lceil D^+\rceil\le\mu+1$, Chebyshev iteration is optimal up to the
factor $\lceil D^+\rceil/D$ and matrix products do not pay. When $D\ge2\mu$,
the best program spends $\log_2(D/\mu)+O(1)$ products and
$\mu+O(M_c\log(M_c/\eps))$ matrix--vector products, and it is optimal up to an
additive $O(1)+\log_2(D^+/D)+M_cn_{M_c}/\mu$ matrix products; the last term is
$O(1)$ once $\mu\ge M_cn_{M_c}$. Between the two cases, when
$\lceil D^+\rceil>\mu+1$ and $D<2\mu$, the lower-bound argument in the proof
gives $\frac D2\tmv\le C^*\le\lceil D^+\rceil\tmv$.

\paragraph{The exponent $9/4$.}
With $\omega=9/4$~\cite{square}, \cref{cor:cost}(iii) reads
\[
 C^{\rm obl}_n=n^{2+\min\{\gamma/2,\ 1/4\}+o(1)}\qquad
 \text{for }t=n^{\gamma}\text{ and }n^{-O(1)}\le\eps\le\tfrac14 .
\]
Matrix products help exactly when $t$ exceeds $n^{1/2+o(1)}$, and for every
fixed $\gamma>\frac12$ the heat kernel costs one matrix multiplication up to a
factor $n^{o(1)}$; for adaptive programs the lower bound needs $\gamma<2$.
This is the same exponent as for a linear system with condition number
$\kappa=n^{\gamma}$ in the same model~\cite[Corollary~1.2]{li27}. The two problems have the same price but
different mechanisms: the linear system factors its Chebyshev residual exactly
through repeated squaring, whereas the exponential admits no such
factorization and must be folded.

\paragraph{Powers and waves.}
The argument depends on the heat kernel only through two properties of its
Chebyshev coefficients: they form a probability distribution that decreases
in $|k|$, and its characteristic function has a Gaussian envelope
(\cref{thm:fold}). Powers of a positive semidefinite contraction share both;
examples are lazy reversible random walks after symmetrization, with accuracy
measured in the Euclidean norm.

\begin{restatable}[Powers of a contraction]{theorem}{ThmPowers}\label{thm:powers}
Let $0<\eps\le\frac14$, let $s\ge4\ln(1/\eps)$ be an integer, and let
$\Deg^{\rm pow}(s)$ be the least degree of a polynomial $p$ with
$|p(\lambda)-\lambda^s|\le\eps$ on $[0,1]$. Consider instances $(P,b)$ with
$P\in\Sn$ and the target $P^sb$.
\begin{enumerate}[(a)]
\item Every program with $M$ matrix products and $V$ matrix--vector products
  that returns an $\eps$-approximation of $P^sb$ for every instance satisfies
  $V2^M\ge\Deg^{\rm pow}(s)\ge\frac14\sqrt{s\ln(1/\eps)}$, in every dimension
  for oblivious programs and for $n\ge\Deg^{\rm pow}(s)+1$ for adaptive ones.
\item For $M=0$, and for every $M\ge1$ with $4^M\le4s/(9\ln(3/\eps))$, there is
  an oblivious program with $M$ matrix products and at most
  $\bigl\lceil\sqrt{s\Lg}/2^M\bigr\rceil+Mn_M$ matrix--vector products that does
  so.
\end{enumerate}
\end{restatable}

Repeated squaring computes $P^sb$ exactly with $\lfloor\log_2s\rfloor$ matrix
products and up to $\log_2s+1$ matrix--vector products. To accuracy $\eps$,
\cref{thm:powers} gives, as in \cref{cor:half},
$\frac12\log_2s+O(\log\log(s/\eps))$ products with polylogarithmically many
matrix--vector products, and $\frac12\log_2s-O(\log\log(s/\eps))$ products are
necessary with that many. For the wave propagator the
picture is different.

\begin{restatable}[Waves]{proposition}{PropWaves}\label{prop:waves}
Consider the target $\cos(tA)b$ for instances with $A\in\Sn$.
\begin{enumerate}[(a)]
\item Let $t\ge\pi$ and $0<\eps<1$. Every program with $M$ matrix products and
  $V$ matrix--vector products that returns $x$ with
  $\|x-\cos(tA)b\|\le\eps\|b\|$ for every instance satisfies
  $V2^M\ge\lfloor t/\pi\rfloor$, in every dimension for oblivious programs and
  for $n\ge\lfloor t/\pi\rfloor+1$ for adaptive ones.
\item Let $t\ge1$ and $0<\eps\le\frac12$, put $k=\lceil\log_2t\rceil$, and let
  $r$ be the least integer $r\ge0$ with $(2r+2)!\ge5^k/\eps$. There is an
  oblivious program with one matrix--vector product and at most
  $k+2\lceil\sqrt{r+1}\rceil-1$ matrix products that does so.
\end{enumerate}
\end{restatable}

Since $r=O(\log(t/\eps))$, with polylogarithmically many matrix--vector
products the least number of matrix products for waves is
$\log_2t\pm O(\sqrt{\log(t/\eps)})$. Squaring is optimal for waves, up to
this additive term, and wasteful by a factor two for heat. In both cases the
number of products is, up to lower-order terms, the logarithm of the
approximate degree, $\frac12\log_2t$ for heat and
$\log_2t$ for waves; the mechanism that reaches it differs.
\Cref{tab:summary} collects the bounds.

\begin{table}[t]
\centering
\caption{Matrix products ($M$) and matrix--vector products ($V$) for the
action of the heat kernel, of matrix powers and of the wave propagator, with
$0<\eps\le\frac14$, $\Lg=\ln(8/\eps)$ and $n_M=O(\log(M/\eps))$. Heat and
powers assume the diffusive regime $t,s\ge4\ln(1/\eps)$; upper bounds with
$M\ge1$ assume $4^M\le4t/(9\ln(3/\eps))$ (with $s$ for powers), and the third
row assumes $t\ge9\ln(3/\eps)$. Lower bounds for adaptive programs assume
$n>\Deg(t)$, $n>\Deg^{\rm pow}(s)$ or $n>\lfloor t/\pi\rfloor$. The cost row is
for oblivious programs (adaptive ones when $\gamma<2$) and $\eps\ge n^{-O(1)}$.
Rows marked ``algorithm'' count what a known method uses; they are not lower
bounds.}
\label{tab:summary}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Target & Resource & Bound & Source\\
\midrule
$e^{-tA}b$ & $V$, no products & $\Deg(t)\in[\frac14\sqrt{t\ln\frac1\eps},\ \sqrt{t\Lg}+\Lg]$ & \cite{aggarwalalman}, Lem.~\ref{lem:heatdegree}\\
$e^{-tA}b$ & $V$ with $M$ products & $[\,\Deg(t)/2^M,\ (\sqrt{t\Lg}+\Lg)/2^M+1+Mn_M\,]$ & Thm.~\ref{thm:rate}\\
$e^{-tA}b$ & $M$, polylog $V$ & $\frac12\log_2t\pm O(\log\log\frac t\eps)$ & Cor.~\ref{cor:half}\\
$e^{-tA}b$ & scaling and squaring & $\log_2t-O(1)$ squarings (algorithm) & \cite{higham05}\\
$e^{-tA}b$ & cost, $\omega=9/4$, $t=n^{\gamma}$ & $n^{2+\min\{\gamma/2,1/4\}+o(1)}$ & Cor.~\ref{cor:cost}\\
\midrule
$P^sb$ & $V$ with $M$ products & $[\,\frac14\sqrt{s\ln\frac1\eps}/2^M,\ \sqrt{s\Lg}/2^M+1+Mn_M\,]$ & Thm.~\ref{thm:powers}\\
$P^sb$ & repeated squaring (exact) & $\lfloor\log_2s\rfloor$ products (algorithm) & folklore\\
\midrule
$\cos(tA)b$ & $M$, polylog $V$ & $\log_2t\pm O(\sqrt{\log(t/\eps)})$ & Prop.~\ref{prop:waves}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Related Work}\label{sec:related}

\paragraph{Scaling and squaring, and few products.}
Moler and Van Loan survey methods for the matrix
exponential~\cite{molervanloan}; Higham's scaling and squaring method chooses
the number of squarings from the norm and a Pad\'e degree~\cite{higham05},
and Al-Mohy and Higham compute the action $e^{tA}b$ with matrix--vector
products only~\cite{almohyhigham}. Paterson and Stockmeyer evaluate a
polynomial of degree $d$ with about $2\sqrt d$ non-scalar multiplications and
show that most polynomials need $\sqrt d$~\cite{patersonstockmeyer}; Fasi
studies the optimality of their scheme~\cite{fasi}, Sastre evaluates selected
polynomials with fewer products~\cite{sastre}, Jarlebring, Fasi and Ringh
optimize computational graphs of products for matrix
functions~\cite{jfr}, and the polynomials computable with $m$ products form a
set of dimension $m^2$~\cite{jl}. These works fix the function and optimize
the degree reachable with a given budget; none of them gives asymptotics in
$t$ or mixes matrix products with matrix--vector products.

\paragraph{Degree and Krylov methods.}
Hochbruck and Lubich analyze Krylov approximations of the
exponential~\cite{hochbrucklubich}; Orecchia, Sachdeva and Vishnoi use
polynomial and rational approximations of $e^{-x}$ in spectral
algorithms~\cite{osv}, and the survey of Sachdeva and Vishnoi gives the
degree bounds $O(\sqrt{t\log(1/\eps)})$ for $e^{-t\lambda}$ and
$\lceil\sqrt{2s\log(2/\eps)}\rceil$ for $\lambda^s$ on
$[-1,1]$~\cite{sachdevavishnoi}. Aggarwal and Alman determine the approximate
degree of $e^{-x}$ on $[0,B]$ up to constant factors in all regimes, and up to
a factor $1+o(1)$ when $\log(1/\eps)\ll B\le\eps^{-o(1)}$~\cite{aggarwalalman}. Our lower
bounds are degree bounds; the point of \cref{thm:rate} is that matrix
products convert degree into matrix--vector products at the exchange rate
$2^M$, up to the Nyquist limit.

\paragraph{Product programs.}
The model and the lower-bound technique (degree accounting and a weighted
extremal instance for adaptive programs) come from~\cite{li27}, which proves
$V2^M\ge N-1$ for linear systems and matches it with a squaring ladder that
factors the Chebyshev residual polynomial exactly. The exponential has no such
factorization; the fold ladder of \cref{thm:fold} replaces it. With divisions
the question changes: Neiger, Pernet and Villard compute Krylov iterates and
high powers of a matrix in essentially matrix multiplication
time~\cite{npv}, and Banks, Garza-Vargas, Kulkarni and Srivastava
diagonalize in nearly matrix multiplication time~\cite{bgks}; both use
divisions.

\paragraph{Dyadic filters.}
Multistage interpolation~\cite{crochiererabiner} and interpolated FIR
filters~\cite{neuvo} implement a narrow filter as a stretched filter $F(z^L)$,
which is cheap but has spectral images, followed by image suppressors. Our
construction is this idea with the Chebyshev polynomial $T_{2^M}$ as the
stretch. Dong and Lin use the product $g(x)g(T_2(x))g(T_4(x))\cdots$ of
low-degree filters at dyadic levels to prepare ground states with
fast-forwarded Hamiltonian evolution~\cite{donglin}; our image-rejection
window (\cref{lem:window}) is such a product. What is new here is the
combination with a periodized Chebyshev series, which turns the filter cascade
into an approximation of a prescribed function, and the resulting tradeoff.
In quantum algorithms the contrast between heat and waves appears as
quadratic fast-forwarding of Markov chains and Gibbs
states~\cite{aperssarlette,chowdhurysomma}.

\paragraph{Organization.}
\Cref{sec:overview} explains the ideas. \Cref{sec:prelims} collects the model
and facts about Chebyshev polynomials and majority polynomials.
\Cref{sec:lower} proves the lower bounds, \cref{sec:fold} constructs the fold
ladder, and \cref{sec:consequences} derives the corollaries, treats waves and
prices squaring. \Cref{sec:open} lists open problems.

\section{Technical Overview}\label{sec:overview}

\paragraph{Chebyshev coefficients are probabilities.}
Put $Y=I-2A$, whose spectrum lies in $[-1,1]$, and $y=\cos\theta$, so that
$\lambda=(1-y)/2=\sin^2(\theta/2)$. Then
\[
 e^{-t\lambda}=e^{-t\sin^2(\theta/2)}=\exp\Bigl(\tfrac t4(e^{i\theta}-1)+\tfrac t4(e^{-i\theta}-1)\Bigr)
 =\EE\,e^{i\theta S},
\]
the characteristic function of $S=N-N'$ for independent Poisson variables
$N,N'$ with mean $t/4$, a Skellam variable. Its probabilities $p_k=\PP(S=k)$
are therefore the Chebyshev coefficients: $e^{-tA}=\sum_{k\in\mathbb Z}p_kT_{|k|}(Y)$.
The variable $S$ has variance $t/2$, so the coefficients are negligible
beyond $|k|\approx\sqrt{t\ln(1/\eps)}$, which is the degree $\Deg(t)$. For
the powers $P^s$ the same holds with $Y=2P-I$ and the centered binomial
variable $\mathrm{Bin}(2s,\frac12)-s$.

\paragraph{The lower bound.}
After $i$ matrix products every listed matrix is a polynomial in $A$ of
degree at most $2^i$, so the output is $q(A)b$ with $\deg q\le V2^M$
(\cref{lem:degree}). A polynomial that approximates $e^{-t\lambda}$ to within
$\eps$ is at most $2\eps$ in absolute value on $[\delta,1]$ with
$\delta=\ln(1/\eps)/t$, and at least $1-\eps$ at $\lambda=0$. Chebyshev's
extremal property bounds its growth off $[\delta,1]$, which gives the middle
expression of \eqref{eq:degree}; this is the argument
of~\cite[Lemma~4.6]{aggarwalalman}, and it is the linear-systems bound
of~\cite{li27} with condition number $1/\delta$. For adaptive programs we place
the eigenvalues at the alternation points of the best approximation and
weight them so that every polynomial of low degree fails on this single
instance (\cref{lem:weights}).

\paragraph{Folding is sampling.}
The squarings $Y_{i+1}=2Y_i^2-I$ give $Y_i=T_{2^i}(Y)$ with one matrix
product each, and $T_m(\cos\theta)=\cos m\theta$. A polynomial in
$Y_M=T_m(Y)$, with $m=2^M$, is a trigonometric polynomial in $m\theta$: it
sees only the coefficients $p_k$ with $m\mid k$. By Poisson summation, the
series with these coefficients is the periodization of
$\varphi(\theta)=e^{-t\sin^2(\theta/2)}$:
\begin{equation}\label{eq:poisson-overview}
 \sum_{j=0}^{m-1}\varphi\Bigl(\theta+\frac{2\pi j}m\Bigr)
 =m\sum_{l\in\mathbb Z}p_{lm}\cos(lm\theta)
 =B(\cos m\theta),\qquad B(u)=m\sum_{l\in\mathbb Z}p_{lm}T_{|l|}(u).
\end{equation}
The function $\varphi$ is a bump of width about $\sqrt{\ln(1/\eps)/t}$ at
$\theta=0$. Periodization adds $m-1$ copies of it, the \emph{images}, at the
points $2\pi j/m$. As long as $m\sqrt{\ln(1/\eps)/t}$ is small the images do
not overlap the bump, and nothing is lost: this is the Nyquist condition
$4^M\le4t/(9\ln(3/\eps))$. The series $B$ needs degree only about
$\Deg(t)/m$ in $u$, since its coefficients are the samples $mp_{lm}$, and it
is applied to $b$ with that many matrix--vector products with $Y_M$
(\cref{fig:fold}).

\paragraph{Image rejection.}
To recover $\varphi$ from its periodization, multiply by a window that is
close to $1$ on the bump and close to $0$ on every image. The window is a
product of $M$ factors,
\[
 W(\theta)=\prod_{i=0}^{M-1}H(\cos2^i\theta),
\]
in which $H$ is a polynomial of degree $O(\log(M/\eps))$ with $H\approx1$ on
$[\frac12,1]$ and $H\approx0$ on $[-1,-\frac12]$; we take the majority
polynomial $H(y)=\PP[\mathrm{Bin}(n,\frac{1+y}2)>\frac n2]$. The image at
$2\pi j/m$ with $j=2^s\cdot\mathrm{odd}$ is killed by the factor with
$i=M-1-s$, because $\cos(2^i\cdot2\pi j/m)=\cos(\pi\cdot\mathrm{odd})=-1$,
while all factors are close to $1$ on the bump (\cref{lem:window}). The
factor $H(\cos2^i\theta)$ is the polynomial $H(Y_i)$, applied with $n$
matrix--vector products. This is the image suppressor of interpolated FIR
filters~\cite{neuvo}, in the dyadic form of~\cite{donglin}. The program
(\cref{fig:ladder}) forms $Y_1,\dots,Y_M$ with $M$ products, applies $B(Y_M)$
truncated to degree $\lceil\Dp(t)/m\rceil$, and then the $M$ filters, for a
total of $\lceil\Dp(t)/m\rceil+Mn_M$ matrix--vector products.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.45cm,y=3.0cm,
  declare function={bump(\x,\c)=exp(-60*sin(deg((\x-\c)/2))^2);
    H(\y)=0.5+0.9375*\y-0.625*\y^3+0.1875*\y^5;}]
\draw[->] (-3.35,0) -- (3.45,0) node[right,font=\small]{$\theta$};
\draw[->] (0,0) -- (0,1.15);
\foreach \x/\l in {-3.14159/{-\pi},-1.5708/{-\frac\pi2},1.5708/{\frac\pi2},3.14159/{\pi}}
  \draw (\x,0.02) -- (\x,-0.02) node[below,font=\scriptsize]{$\l$};
\node[below,font=\scriptsize] at (0,-0.02) {$0$};
\fill[gray!25,domain=-3.1416:3.1416,samples=241,variable=\x]
  (-3.1416,0) -- plot (\x,{bump(\x,0)+bump(\x,1.5708)+bump(\x,-1.5708)+bump(\x,3.14159)}) -- (3.1416,0) -- cycle;
\draw[thick,domain=-3.1416:3.1416,samples=241,variable=\x]
  plot (\x,{bump(\x,0)});
\draw[densely dashed,thick,domain=-3.1416:3.1416,samples=241,variable=\x]
  plot (\x,{H(cos(deg(\x)))*H(cos(deg(2*\x)))});
\begin{scope}[shift={(3.75,0.95)},font=\scriptsize]
  \fill[gray!25] (0,-0.03) rectangle (0.3,0.03);
  \node[anchor=west] at (0.38,0) {$B(\cos4\theta)$: bump and images};
  \draw[thick] (0,-0.18) -- (0.3,-0.18);
  \node[anchor=west] at (0.38,-0.18) {target $\varphi(\theta)$};
  \draw[densely dashed,thick] (0,-0.36) -- (0.3,-0.36);
  \node[anchor=west] at (0.38,-0.36) {window $W(\theta)$};
\end{scope}
\end{tikzpicture}
\caption{Folding for $t=60$ and $M=2$. The shaded region is the periodization
$B(\cos4\theta)=\sum_j\varphi(\theta+2\pi j/4)$, a polynomial in
$T_4(Y)$. The solid curve is the target $\varphi(\theta)=e^{-t\sin^2(\theta/2)}$,
and the dashed curve is the window $W(\theta)=H(\cos\theta)H(\cos2\theta)$
with the majority polynomial of degree five. The factor $H(\cos2\theta)$ kills
the images at $\pm\pi/2$ and $H(\cos\theta)$ kills the image at $\pi$;
$W\cdot B(\cos4\theta)$ approximates $\varphi$. Larger degrees make the window
sharper.}
\label{fig:fold}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.55cm,y=1.05cm,
  mat/.style={draw,rounded corners=2pt,minimum width=1.05cm,minimum height=0.6cm,inner sep=2pt,font=\small},
  vec/.style={draw,circle,minimum size=0.55cm,inner sep=0pt,font=\small},
  prod/.style={-{Stealth[length=2.2mm]},thick},
  mv/.style={-{Stealth[length=2.2mm]},densely dashed}]
\node[mat] (Y0) at (6.6,1.2) {$Y_0$};
\node[mat] (Y1) at (5.0,1.2) {$Y_1$};
\node (dots) at (3.75,1.2) {$\cdots$};
\node[mat] (Ys1) at (2.5,1.2) {$Y_{M-1}$};
\node[mat] (Ys) at (0.6,1.2) {$Y_M$};
\draw[prod] (Y0) -- node[above,font=\scriptsize]{$2Y_0^2-I$} (Y1);
\draw[prod] (Y1) -- (dots);
\draw[prod] (dots) -- (Ys1);
\draw[prod] (Ys1) -- node[above,font=\scriptsize]{$2Y_{M-1}^2-I$} (Ys);
\node[vec] (b) at (-0.9,0) {$b$};
\node[vec] (z0) at (1.6,0) {};
\node[vec] (z1) at (3.3,0) {};
\node (zd) at (4.2,0) {$\cdots$};
\node[vec] (z2) at (5.0,0) {};
\node[vec] (x) at (7.7,0) {$x$};
\draw[mv] (b) -- node[below,font=\scriptsize]{$B_d(Y_M)$} (z0);
\draw[mv] (z0) -- node[below,font=\scriptsize]{$H(Y_{M-1})$} (z1);
\draw[mv] (z1) -- (zd);
\draw[mv] (zd) -- (z2);
\draw[mv] (z2) -- node[below,font=\scriptsize]{$H(Y_0)$} (x);
\draw[densely dotted,gray] (Ys) -- (0.35,0.25);
\draw[densely dotted,gray] (Ys1) -- (2.45,0.25);
\draw[densely dotted,gray] (Y0) -- (6.35,0.25);
\end{tikzpicture}
\caption{The fold ladder for $e^{-tA}b$. Solid arrows are matrix products
($M$ in all), forming $Y_i=T_{2^i}(I-2A)$. Dashed arrows are matrix--vector
products: $d=\lceil\Dp(t)/2^M\rceil$ for the sampled series $B_d(Y_M)$, then
$n_M$ for each image-rejection filter $H(Y_i)$.}
\label{fig:ladder}
\end{figure}

\paragraph{What squaring buys.}
Scaling and squaring doubles the time: from $e^{-TA}$ it forms $e^{-2TA}$.
Even if the matrix $e^{-TA}$ were given exactly, approximating $e^{-tA}b$ by
$q(e^{-TA})b$ needs $\deg q\ge\frac16\sqrt{t\ln(1/\eps)/T}$ for
$1\le T\le t/\ln(1/\eps)$ (\cref{prop:squaring}): in the variable
$z=e^{-T\lambda}$ the target is $z^{t/T}$, which is as hard as the heat kernel
at time $t/T$. For programs that use only the matrix $e^{-TA}$, each squaring
thus lowers the degree bound by $\sqrt2$, whereas one fold halves the degree
that the program still has to supply. We prove no such bound for programs
that also keep $A$. For waves the degree of $\cos(t\lambda)$ is linear in $t$,
and $\cos2x=T_2(\cos x)$ makes squaring and folding coincide; there, scaling
and squaring is optimal up to lower-order terms.

\section{Preliminaries}\label{sec:prelims}

\subsection{Product programs}

\begin{definition}[Product programs~\cite{li27}]\label{def:program}
Fix $n$. A \emph{product program} receives a symmetric matrix
$A\in\mathbb R^{n\times n}$ and a vector $b\in\mathbb R^n$. It keeps a list of
matrices, initially $(I,A)$, and a list of vectors, initially $(b)$, and
executes instructions, each of which appends one of the following:
\begin{enumerate}[(i)]
\item a linear combination of listed matrices, or of listed vectors;
\item the product $PQ$ of two listed matrices, a \emph{matrix product};
\item the product $Pv$ of a listed matrix and a listed vector, a
  \emph{matrix--vector product}.
\end{enumerate}
The output is a listed vector. The program is \emph{oblivious} if its
instructions and coefficients are fixed in advance (they may depend on $n$,
$t$, $\eps$, $\tmm$ and $\tmv$), and \emph{adaptive} if the number and kinds of
instructions, the listed items they use, and the coefficients may be arbitrary
functions of $A$ and $b$. Arithmetic is exact and coefficients are real. For
an oblivious program the numbers $M$ of matrix products and $V$ of
matrix--vector products are fixed and its cost is $M\tmm+V\tmv$. For an
adaptive program let $M(A,b)$ and $V(A,b)$ be the numbers it uses on $(A,b)$;
it uses at most $M$ and $V$ of them if $M(A,b)\le M$ and $V(A,b)\le V$ on every
instance of the class, and its cost is the supremum of
$M(A,b)\tmm+V(A,b)\tmv$ over the class.
\end{definition}

For matrix powers the input matrix is $P$ instead of $A$. Every program we
construct for the heat kernel and for powers forms $O(M+1)$ combinations of
$O(1)$ matrices and $O(V+1)$ combinations of vectors, so charging for linear
combinations would change its cost by at most a constant factor when
$\tmm\ge\tmv\ge n^2$. The program for waves also forms $O(r)$ combinations of
matrices in the Paterson--Stockmeyer step.

\begin{lemma}[Degree accounting~{\cite[Lemma~4.1]{li27}}]\label{lem:degree}
In every product program, including adaptive ones, each matrix listed after
$i$ matrix products equals $p(A)$ for a polynomial $p$ of degree at most
$2^i$, and the output equals $q(A)b$ for a polynomial $q$ of degree at most
$V2^M$; the coefficients may depend on $A$ and $b$.
\end{lemma}

\begin{proof}
The matrices $I$ and $A$ have degree $0$ and $1$, combinations do not raise the
largest degree, and a product of two matrices of degree at most $2^{i-1}$ has
degree at most $2^i$. Every listed vector is $q(A)b$; a combination does not
raise the largest degree of $q$, and a matrix--vector product raises it by at
most $2^M$.
\end{proof}

\subsection{Chebyshev polynomials}

The Chebyshev polynomials satisfy $T_0=1$, $T_1(y)=y$ and
$T_{k+1}(y)=2yT_k(y)-T_{k-1}(y)$. We use the following standard
facts~\cite{rivlin}: $T_k(\cos\theta)=\cos k\theta$, hence $|T_k|\le1$ on
$[-1,1]$ and $T_k\circ T_l=T_{kl}$, in particular $T_{2l}=2T_l^2-1$; and for
$y\ge1$, $T_k(y)=\cosh(k\arccosh y)$. A sum $\sum_{k=0}^dc_kT_k(Y)v$ is
computed with $d$ matrix--vector products with $Y$ by Clenshaw's recurrence or
by the three-term recurrence.

\begin{lemma}[Chebyshev growth]\label{lem:growth}
Let $\alpha<\beta$, let $p$ be a polynomial of degree at most $D$ with
$|p|\le\eta$ on $[\alpha,\beta]$, and let $\ell$ be the increasing affine map
of $[\alpha,\beta]$ onto $[-1,1]$. Then $|p(x)|\le\eta\,T_D(|\ell(x)|)$ for
every real $x$ with $|\ell(x)|\ge1$.
\end{lemma}

\begin{proof}
This is Chebyshev's extremal property~\cite{rivlin}; we include the short
argument. If $|\ell(x_0)|=1$, then $x_0$ is an endpoint of $[\alpha,\beta]$
and there is nothing to prove. Suppose that $|\ell(x_0)|>1$ and
$|p(x_0)|>\eta\,T_D(|\ell(x_0)|)$, and put
\[
 r(x)=p(x_0)\,\frac{T_D(\ell(x))}{T_D(\ell(x_0))} ,
\]
a polynomial of degree at most $D$ with $r(x_0)=p(x_0)$; here
$|T_D(\ell(x_0))|=T_D(|\ell(x_0)|)\ge1$. At the $D+1$ points of
$[\alpha,\beta]$ where $T_D\circ\ell=\pm1$ the values of $r$ are $\pm c\eta$,
with alternating signs, for $c=|p(x_0)|/(\eta T_D(|\ell(x_0)|))>1$. Since
$|p|\le\eta<c\eta$ there, $r-p$ alternates in sign at these points, so it has
at least $D$ zeros in $[\alpha,\beta]$, and it also vanishes at $x_0$. A
polynomial of degree at most $D$ with $D+1$ zeros is zero, so $r=p$, which
contradicts $|r|=c\eta>\eta$ at the alternation points.
\end{proof}

\subsection{Majority polynomials}

For odd $n$ let
\[
 H_n(y)=\PP\bigl[\mathrm{Bin}\bigl(n,\tfrac{1+y}2\bigr)>\tfrac n2\bigr]
 =\sum_{k>n/2}\binom nk\Bigl(\frac{1+y}2\Bigr)^k\Bigl(\frac{1-y}2\Bigr)^{n-k},
\]
a polynomial of degree at most $n$.

\begin{lemma}\label{lem:majority}
Let $n$ be odd. Then $0\le H_n\le1$ on $[-1,1]$, $H_n(-y)=1-H_n(y)$,
$H_n(y)\ge1-e^{-n/8}$ for $y\ge\frac12$, and $H_n(y)\le e^{-n/8}$ for
$y\le-\frac12$.
\end{lemma}

\begin{proof}
On $[-1,1]$ the value $H_n(y)$ is a probability. Exchanging successes and
failures gives $H_n(-y)=\PP[\mathrm{Bin}(n,\frac{1-y}2)>\frac n2]=
\PP[\mathrm{Bin}(n,\frac{1+y}2)<\frac n2]=1-H_n(y)$, because $n$ is odd. For
$y\ge\frac12$ the success probability is $p\ge\frac34$, and Hoeffding's
inequality gives $1-H_n(y)=\PP[\mathrm{Bin}(n,p)-np<-n(p-\frac12)]\le
e^{-2n(p-1/2)^2}\le e^{-n/8}$. The last claim follows by symmetry.
\end{proof}

\subsection{Two lattice distributions}

Let $S=N-N'$ with $N,N'$ independent Poisson variables of mean $t/4$, and let
$X_s=\mathrm{Bin}(2s,\frac12)-s$.

\begin{lemma}\label{lem:distributions}
Both $S$ and $X_s$ are symmetric integer variables whose probabilities are
nonincreasing in $|k|$. Their characteristic functions are
$\EE e^{i\theta S}=e^{-t\sin^2(\theta/2)}$ and
$\EE e^{i\theta X_s}=\cos^{2s}(\theta/2)$, and
$|\cos^{2s}(\theta/2)|\le e^{-s\sin^2(\theta/2)}$. For every $D>0$,
\[
 \PP(|S|\ge D)\le2\exp\Bigl(-\frac{D^2}{t+2D/3}\Bigr),\qquad
 \PP(|X_s|\ge D)\le2e^{-D^2/s}.
\]
\end{lemma}

\begin{proof}
\emph{Characteristic functions.} A Poisson variable of mean $\nu$ has
$\EE e^{i\theta N}=e^{\nu(e^{i\theta}-1)}$, so
$\EE e^{i\theta S}=e^{(t/4)(e^{i\theta}+e^{-i\theta}-2)}=e^{-(t/2)(1-\cos\theta)}
=e^{-t\sin^2(\theta/2)}$. Similarly
$\EE e^{i\theta X_s}=((e^{i\theta/2}+e^{-i\theta/2})/2)^{2s}=\cos^{2s}(\theta/2)$,
and $\cos^{2s}(\theta/2)=(1-\sin^2(\theta/2))^s\le e^{-s\sin^2(\theta/2)}$.

\emph{Monotonicity.} A sequence $(a_k)$ without internal zeros is log-concave
if $a_k^2\ge a_{k-1}a_{k+1}$. The Poisson and binomial probabilities are
log-concave, and reflection $k\mapsto-k$ preserves log-concavity. The
convolution of two finite log-concave sequences of positive terms is
log-concave~\cite{hoggar}. Truncating a log-concave sequence to a finite
interval keeps it log-concave, the convolutions of the truncations of two
summable sequences converge termwise to their convolution, and the inequality
$a_k^2\ge a_{k-1}a_{k+1}$ survives the limit. Hence the probabilities of $S$
and $X_s$, which are positive on $\mathbb Z$ and on $\{-s,\dots,s\}$
respectively, are log-concave, and they are symmetric. For a log-concave sequence the ratios
$a_{k+1}/a_k$ are nonincreasing; symmetry gives $a_1/a_0=a_{-1}/a_0\le a_0/a_{-1}=a_0/a_1$,
so $a_1\le a_0$, and then $a_{k+1}/a_k\le a_1/a_0\le1$ for every $k\ge0$.

\emph{Tails.} The series of $\cosh\lambda-1$ has the terms
$\lambda^{2k}/(2k)!\le\frac{\lambda^2}2(\lambda/3)^{2k-2}$, because
$(2k)!\ge2\cdot9^{k-1}$; hence $\cosh\lambda-1\le\lambda^2/(2(1-\lambda/3))$ for
$0\le\lambda<3$. With $\sigma^2=t/2$,
$\EE e^{\lambda S}=e^{(t/2)(\cosh\lambda-1)}\le
\exp(\sigma^2\lambda^2/(2(1-\lambda/3)))$. Markov's inequality with
$\lambda=D/(\sigma^2+D/3)<3$ gives $1-\lambda/3=\sigma^2/(\sigma^2+D/3)$, so
the exponent is $\lambda D/2-\lambda D=-D^2/(2\sigma^2+2D/3)$; by symmetry
$\PP(|S|\ge D)\le2e^{-D^2/(t+2D/3)}$. The variable $X_s$ is a sum of $2s$
independent steps in $[-\frac12,\frac12]$, and Hoeffding's inequality gives
$\PP(X_s\ge D)\le e^{-2D^2/(2s)}$.
\end{proof}

\section{Lower Bounds}\label{sec:lower}

For a continuous function $f$ on $[0,1]$ and $D\ge0$ let
$E_D(f)=\min_{\deg p\le D}\max_{[0,1]}|p-f|$, and let $D_\eps(f)$ be the least
$D$ with $E_D(f)\le\eps$.

\begin{lemma}[A weighted extremal instance]\label{lem:weights}
Let $D\ge0$ and $E=E_D(f)>0$. There are points
$0\le x_0<x_1<\dots<x_{D+1}\le1$ and weights $w_i>0$ with $\sum_iw_i=1$ such
that every polynomial $p$ of degree at most $D$ satisfies
\[
 \sum_{i=0}^{D+1}w_i\,\bigl(f(x_i)-p(x_i)\bigr)^2\ \ge\ E^2 .
\]
\end{lemma}

\begin{proof}
The plan is to find a linear functional that annihilates polynomials of
degree at most $D$, takes the value $\pm E$ on $f$, and is dominated by the
weighted $\ell_2$ norm. By Chebyshev's equioscillation
theorem~\cite{rivlin} a best approximation $p^*$ of degree at most
$D$ exists, and there are points $x_0<\dots<x_{D+1}$ in $[0,1]$ and a sign
$\sigma$ with $f(x_i)-p^*(x_i)=\sigma(-1)^iE$. Put
$u_i=1/\prod_{j\ne i}(x_i-x_j)$, whose sign is $(-1)^{D+1-i}$. The sum
$\sum_iu_ig(x_i)$ is the divided difference of $g$ at the $D+2$ points, which
vanishes for every polynomial $g$ of degree at most $D$. Hence for every such
$p$,
\[
 \sum_iu_i\bigl(f(x_i)-p(x_i)\bigr)=\sum_iu_i\bigl(f(x_i)-p^*(x_i)\bigr)
 =\sigma E\sum_iu_i(-1)^i=\pm E\sum_i|u_i| .
\]
With $w_i=|u_i|/\sum_j|u_j|$ this reads
$|\sum_iw_i(-1)^{D+1-i}(f(x_i)-p(x_i))|=E$. The left side is at most
$\sum_iw_i|f(x_i)-p(x_i)|$, which is at most
$(\sum_iw_i(f(x_i)-p(x_i))^2)^{1/2}$ by the Cauchy--Schwarz inequality.
\end{proof}

\begin{proposition}[Degree bound for programs]\label{prop:reduction}
Let $f$ be continuous on $[0,1]$ and $0<\eps<1$. If a product program with $M$
matrix products and $V$ matrix--vector products returns $x$ with
$\|x-f(A)b\|\le\eps\|b\|$ for every instance with $A\in\Sn$, then
$V2^M\ge D_\eps(f)$ if the program is oblivious, and
$V2^M\ge\min\{D_\eps(f),\,n-1\}$ if it is adaptive. For adaptive programs the
conclusion already holds on one instance that depends only on $n$, $f$ and
$\eps$.
\end{proposition}

\begin{proof}
By \cref{lem:degree} the output is $q(A)b$ with $\deg q\le V2^M$.

\emph{Oblivious programs.} The polynomial $q$ is fixed. On the instances
$A=\lambda I$, $b=e_1$, the error is $|q(\lambda)-f(\lambda)|$, so
$\max_{[0,1]}|q-f|\le\eps$ and $\deg q\ge D_\eps(f)$.

\emph{Adaptive programs.} Put $D'=\min\{D_\eps(f),n-1\}-1$. In the trivial
case $D'<0$ there is nothing to prove. Otherwise $n\ge D'+2$, and
$E_{D'}(f)>\eps$ because $D'<D_\eps(f)$. Take the points and weights of
\cref{lem:weights} for $D'$, let $A$ be diagonal with entries
$x_0,\dots,x_{D'+1}$ followed by $n-D'-2$ entries equal to $x_{D'+1}$, and let
$b=(\sqrt{w_0},\dots,\sqrt{w_{D'+1}},0,\dots,0)$, a unit vector. Let $M(A,b)\le M$ and $V(A,b)\le V$ be the numbers that the program uses on
this instance. If $V(A,b)2^{M(A,b)}\le D'$, then the output $q(A)b$ has
$\deg q\le D'$ and error $(\sum_iw_i(f(x_i)-q(x_i))^2)^{1/2}\ge E_{D'}(f)>\eps$.
Hence $V2^M\ge V(A,b)2^{M(A,b)}\ge D'+1$.
\end{proof}

\begin{lemma}[Degree of the heat kernel]\label{lem:heatdegree}
Let $0<\eps\le\frac14$, $t>\ln(1/\eps)$ and $\delta=\ln(1/\eps)/t$. Then
\[
 \frac{\arccosh\frac{1-\eps}{2\eps}}{2\artanh\sqrt\delta}\ \le\ \Deg(t)\ \le\
 \lfloor\Dp(t)\rfloor .
\]
If moreover $t\ge4\ln(1/\eps)$, then $\Deg(t)\ge\frac14\sqrt{t\ln(1/\eps)}$.
\end{lemma}

\begin{proof}
\emph{Lower bound.} Let $p$ have degree $D$ and $|p(\lambda)-e^{-t\lambda}|\le\eps$
on $[0,1]$. For $\lambda\in[\delta,1]$, $e^{-t\lambda}\le\eps$, so $|p|\le2\eps$
there, while $p(0)\ge1-\eps$. The increasing affine map of $[\delta,1]$ onto
$[-1,1]$ sends $0$ to $-(1+\delta)/(1-\delta)$, so \cref{lem:growth} gives
$1-\eps\le2\eps\cosh\bigl(D\arccosh\frac{1+\delta}{1-\delta}\bigr)$. Since
$\cosh2u=(1+\tanh^2u)/(1-\tanh^2u)$, taking $\tanh u=\sqrt\delta$ shows
$\arccosh\frac{1+\delta}{1-\delta}=2\artanh\sqrt\delta$, and the bound follows.

\emph{The explicit constant.} Since $\sqrt{x^2-1}\ge x-1/x$ for $x\ge1$,
$\arccosh x\ge\ln(2x-1/x)$. For $x=\frac{1-\eps}{2\eps}$ and $\eps\le\frac14$,
$2x-1/x=\frac{1-\eps}\eps-\frac{2\eps}{1-\eps}\ge\frac1\eps-\frac53\ge\frac7{12\eps}$,
so $\arccosh\frac{1-\eps}{2\eps}\ge\ln\frac1\eps-\ln\frac{12}7\ge
0.61\ln\frac1\eps$, using $\ln(1/\eps)\ge\ln4$. The series of $\artanh$ has
positive coefficients, so $\artanh(x)/x$ increases, and for
$\sqrt\delta\le\frac12$ we get $2\artanh\sqrt\delta\le4\artanh(\tfrac12)\sqrt\delta
\le2.198\sqrt\delta$. Dividing, $\Deg(t)\ge\frac{0.61}{2.198}
\sqrt{t\ln(1/\eps)}\ge\frac14\sqrt{t\ln(1/\eps)}$.

\emph{Upper bound.} By \cref{lem:distributions},
$e^{-t(1-\cos\theta)/2}=\sum_kp_k\cos k\theta$ with $p_k=\PP(S=k)$, so
$e^{-t\lambda}=\sum_kp_kT_{|k|}(1-2\lambda)$. Truncating at degree $D$ leaves an
error at most $\sum_{|k|>D}p_k=\PP(|S|>D)$ on $[0,1]$. For $D_0=\sqrt{t\Lg}+\Lg$
one checks $D_0^2=t\Lg+2\Lg\sqrt{t\Lg}+\Lg^2\ge(t+\tfrac23D_0)\Lg$, so
\cref{lem:distributions} gives, since $S$ is an integer,
$\PP(|S|>\lfloor D_0\rfloor)=\PP(|S|\ge\lfloor D_0\rfloor+1)\le\PP(|S|\ge D_0)\le
2e^{-\Lg}=\eps/4$. Truncation at degree $\lfloor D_0\rfloor$ therefore suffices.
\end{proof}

\begin{lemma}[Degree of powers]\label{lem:powdegree}
Let $0<\eps\le\frac14$, let $s>\ln(1/\eps)$ be an integer, and $u=\ln(1/\eps)/s$.
Then
\[
 \frac{\arccosh\frac{1-\eps}{2\eps}}{\arccosh(2e^{u}-1)}\ \le\
 \Deg^{\rm pow}(s)\ \le\ \bigl\lceil\sqrt{s\Lg}\bigr\rceil ,
\]
and $\Deg^{\rm pow}(s)\ge\frac14\sqrt{s\ln(1/\eps)}$ when $s\ge4\ln(1/\eps)$.
\end{lemma}

\begin{proof}
\emph{Lower bound.} A polynomial $p$ of degree $D$ with $|p-\lambda^s|\le\eps$ on
$[0,1]$ has $|p|\le2\eps$ on $[0,a]$ with $a=\eps^{1/s}=e^{-u}$ and $p(1)\ge1-\eps$.
The increasing affine map of $[0,a]$ onto $[-1,1]$ sends $1$ to $2/a-1=2e^u-1$,
and \cref{lem:growth} gives the bound. For the constant, $2e^u-1=\cosh(2v)$ with
$\sinh v=\sqrt{e^u-1}$, so $\arccosh(2e^u-1)=2\arcsinh\sqrt{e^u-1}\le2\sqrt{e^u-1}$.
For $u\le\frac14$, $(e^u-1)/u\le4(e^{1/4}-1)\le1.137$, so the denominator is at
most $2.133\sqrt u$, and with $\arccosh\frac{1-\eps}{2\eps}\ge0.61\ln\frac1\eps$
from the proof of \cref{lem:heatdegree} the ratio is at least
$0.285\sqrt{s\ln(1/\eps)}$.

\emph{Upper bound.} With $\lambda=(1+\cos\theta)/2=\cos^2(\theta/2)$,
\cref{lem:distributions} gives
$\lambda^s=\sum_k\PP(X_s=k)T_{|k|}(2\lambda-1)$, and truncation at degree
$D=\lceil\sqrt{s\Lg}\rceil$ leaves an error at most $\PP(|X_s|\ge\sqrt{s\Lg})\le
2e^{-\Lg}=\eps/4$.
\end{proof}

\begin{lemma}[Degree of waves]\label{lem:wavedegree}
Let $t\ge\pi$ and $0<\eps<1$. Every polynomial $p$ with
$|p(\lambda)-\cos(t\lambda)|\le\eps$ on $[0,1]$ has degree at least
$\lfloor t/\pi\rfloor$.
\end{lemma}

\begin{proof}
Let $K=\lfloor t/\pi\rfloor$. The points $\lambda_k=k\pi/t$, $0\le k\le K$, lie in
$[0,1]$ and $\cos(t\lambda_k)=(-1)^k$. Since $\eps<1$, $p(\lambda_k)$ has the sign
$(-1)^k$, so $p$ has a zero between consecutive points, $K$ zeros in all.
\end{proof}

\begin{proof}[Proof of the lower bounds in \cref{thm:rate,thm:powers,prop:waves}]
We use \cref{prop:reduction} with $f(\lambda)=e^{-t\lambda}$, with
$f(\lambda)=\lambda^s$ and $P$ in place of $A$, and with $f(\lambda)=\cos(t\lambda)$.
In each case the dimension assumed for adaptive programs makes $n-1$ at least
the claimed bound, so $V2^M$ is at least the claimed bound for both kinds of
program. The degree bounds are \cref{lem:heatdegree,lem:powdegree,lem:wavedegree}.
\end{proof}

\section{The Fold Ladder}\label{sec:fold}

The upper bounds come from one theorem about characteristic functions of
lattice distributions.

\begin{theorem}[Fold ladder]\label{thm:fold}
Let $X$ be a symmetric integer random variable whose probabilities
$p_k=\PP(X=k)$ are nonincreasing in $|k|$, let $\varphi(\theta)=\EE e^{i\theta X}=
\sum_kp_k\cos k\theta$, and let $\tau>0$ satisfy
$|\varphi(\theta)|\le e^{-\tau\sin^2(\theta/2)}$ for all real $\theta$. Put
$f(y)=\sum_{k\in\mathbb Z}p_kT_{|k|}(y)$, so that $f(\cos\theta)=\varphi(\theta)$.
Let $0<\eps\le\frac14$, let $M\ge1$ and $m=2^M$ satisfy
\begin{equation}\label{eq:nyquist}
 m^2\le\frac{4\tau}{9\ln(3/\eps)},
\end{equation}
let $d\ge0$ be an integer with $\PP(|X|>dm)\le\eps/4$, and let $n$ be an odd
integer with $n\ge8\ln(3M/\eps)$. Then the polynomial
\[
 F(y)=B_d\bigl(T_m(y)\bigr)\prod_{i=0}^{M-1}H_n\bigl(T_{2^i}(y)\bigr),\qquad
 B_d(u)=m\,p_0+2m\sum_{l=1}^{d}p_{lm}T_l(u),
\]
satisfies $|F(y)-f(y)|\le\eps$ for all $y\in[-1,1]$. Consequently, for every
symmetric matrix $Y$ with spectrum in $[-1,1]$ that is a linear combination of
$I$ and $A$, there is an oblivious program with $M$ matrix products and $d+Mn$
matrix--vector products that returns $x$ with $\|x-f(Y)b\|\le\eps\|b\|$.
\end{theorem}

The series for $f$ converges absolutely and uniformly because $\sum_kp_k=1$.
We fix the notation of the theorem for the rest of this section, and write
$g(\theta)=\sum_{j=0}^{m-1}\varphi(\theta+2\pi j/m)$ and
$W(\theta)=\prod_{i=0}^{M-1}H_n(\cos2^i\theta)$, so that
$F(\cos\theta)=B_d(\cos m\theta)W(\theta)$. For real $\theta$ let
$\rho(\theta)$ be the distance from $\theta$ to $2\pi\mathbb Z$. Since
$\sin(x)\ge2x/\pi$ on $[0,\pi/2]$, the hypothesis on $\varphi$ gives
\begin{equation}\label{eq:envelope}
 |\varphi(\theta)|\le e^{-\tau\rho(\theta)^2/\pi^2}.
\end{equation}

\begin{lemma}[Sampling]\label{lem:sampling}
Let $B_\infty(u)=mp_0+2m\sum_{l\ge1}p_{lm}T_l(u)$. Then
$g(\theta)=B_\infty(\cos m\theta)$ for every real $\theta$, and
$|B_\infty(u)-B_d(u)|\le\PP(|X|>dm)$ for every $u\in[-1,1]$.
\end{lemma}

\begin{proof}
For an integer $k$, $\sum_{j=0}^{m-1}e^{ik(\theta+2\pi j/m)}$ equals $me^{ik\theta}$
if $m$ divides $k$ and $0$ otherwise. Summing against $p_k$, which is
absolutely summable, gives $g(\theta)=m\sum_lp_{lm}e^{ilm\theta}=
m\sum_lp_{lm}\cos(lm\theta)$ by symmetry, which is $B_\infty(\cos m\theta)$. For
the truncation, $|T_l|\le1$ gives $\sup|B_\infty-B_d|\le2m\sum_{l>d}p_{lm}$. For
$l\ge1$ each of the $m$ numbers $p_k$ with $(l-1)m<k\le lm$ is at least
$p_{lm}$, because the probabilities decrease in $|k|$, so $mp_{lm}\le
\sum_{(l-1)m<k\le lm}p_k$. Summing over $l>d$ gives
$2m\sum_{l>d}p_{lm}\le2\PP(X>dm)=\PP(|X|>dm)$.
\end{proof}

\begin{lemma}[Images]\label{lem:images}
For every real $\theta$ there are $j^*\in\{0,\dots,m-1\}$ and
$\theta'\in[-\pi/m,\pi/m]$ with $\theta+2\pi j^*/m\equiv\theta'\pmod{2\pi}$, and
\[
 S(\theta)=\sum_{j\ne j^*}\bigl|\varphi(\theta+2\pi j/m)\bigr|\ \le\
 \frac{2e^{-\tau/m^2}}{1-e^{-8\tau/m^2}} .
\]
\end{lemma}

\begin{proof}
The points $\theta+2\pi j/m$, $0\le j<m$, form one coset of
$(2\pi/m)\mathbb Z$ modulo $2\pi$, so they are congruent to the points
$\theta'+2\pi k/m$ with $-m/2<k\le m/2$ for the representative $\theta'$ of
the coset in $[-\pi/m,\pi/m]$; the index $k=0$ corresponds to $j^*$. For
$k\ne0$, $|\theta'+2\pi k/m|$ lies between $(2|k|-1)\pi/m$ and
$(2|k|+1)\pi/m\le\pi+\pi/m$, and if it exceeds $\pi$ its distance to $2\pi$ is
at least $(m-1)\pi/m\ge(2|k|-1)\pi/m$. Hence the point with index $k$ has
$\rho\ge(2|k|-1)\pi/m$, and each value of $|k|$ occurs at most twice. By
\eqref{eq:envelope} and $(2k-1)^2\ge1+8(k-1)$,
\[
 S(\theta)\le2\sum_{k\ge1}e^{-\tau(2k-1)^2/m^2}\le2e^{-\tau/m^2}
 \sum_{k\ge1}e^{-8\tau(k-1)/m^2}=\frac{2e^{-\tau/m^2}}{1-e^{-8\tau/m^2}} .
\qedhere
\]
\end{proof}

\begin{lemma}[Window]\label{lem:window}
Let $r=2\pi/(3m)$ and $\eta=e^{-n/8}$. Then $0\le W\le1$ everywhere, and in the
notation of \cref{lem:images} with $|\theta'|\le r$:
\begin{enumerate}[(a)]
\item if $j^*=0$, then $W(\theta)\ge1-M\eta$;
\item if $j^*\ne0$, then $W(\theta)\le\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each factor lies in $[0,1]$ by \cref{lem:majority}. For $0\le i\le M-1$,
$2^ir\le2^{M-1}r=\pi/3$.

(a) Here $\theta\equiv\theta'$, so $\cos(2^i\theta)=\cos(2^i\theta')\ge
\cos(\pi/3)=\frac12$ for every $i<M$. Each factor is at least $1-\eta$ by
\cref{lem:majority}, and $(1-\eta)^M\ge1-M\eta$.

(b) Write $j^*=2^su$ with $u$ odd and $0\le s\le M-1$, and put $i=M-1-s$. Then
$2^i\theta\equiv2^i\theta'-2\pi\cdot2^{i+s}u/2^M=2^i\theta'-\pi u$ modulo
$2\pi$, so $\cos(2^i\theta)=-\cos(2^i\theta')\le-\frac12$. This factor is at
most $\eta$ by \cref{lem:majority}, and the others are at most $1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:fold}]
Fix $\theta$ and $y=\cos\theta$, and split
\[
 |F(y)-f(y)|\le W(\theta)\,\bigl|B_d(\cos m\theta)-B_\infty(\cos m\theta)\bigr|
 +\bigl|W(\theta)g(\theta)-\varphi(\theta)\bigr| .
\]
The first term is at most $\PP(|X|>dm)\le\eps/4$ by \cref{lem:sampling} and
$W\le1$. For the second, take $j^*$ and $\theta'$ from \cref{lem:images}, put
$r=2\pi/(3m)$ and $\eta=e^{-n/8}\le\eps/(3M)$, and note that
\eqref{eq:nyquist} gives $e^{-\tau r^2/\pi^2}=e^{-4\tau/(9m^2)}\le\eps/3$.

\emph{The bump, $j^*=0$.} Then $Wg-\varphi=(W-1)\varphi(\theta)+
W\sum_{j\ne0}\varphi(\theta+2\pi j/m)$, so
$|Wg-\varphi|\le|W(\theta)-1|\,|\varphi(\theta)|+S(\theta)$. If
$|\theta'|\le r$, then $|W-1|\le M\eta\le\eps/3$ by \cref{lem:window}(a). If
$|\theta'|>r$, then $|W-1|\le1$ and $|\varphi(\theta)|\le e^{-\tau r^2/\pi^2}
\le\eps/3$ by \eqref{eq:envelope}, since $\rho(\theta)=|\theta'|$.

\emph{An image, $j^*\ne0$.} The term $\varphi(\theta)$ belongs to the sum
$S(\theta)$, so $|Wg-\varphi|\le W(\theta)|\varphi(\theta')|+S(\theta)+
|\varphi(\theta)|\le W(\theta)|\varphi(\theta')|+2S(\theta)$. If
$|\theta'|\le r$, then $W\le\eta\le\eps/3$ by \cref{lem:window}(b). If
$|\theta'|>r$, then $|\varphi(\theta')|\le\eps/3$.

\emph{The sum over images.} In both cases $|Wg-\varphi|\le\eps/3+2S(\theta)$.
By \eqref{eq:nyquist}, $\tau/m^2\ge\frac94\ln(3/\eps)\ge\frac94\ln12>5.5$, so
\cref{lem:images} gives $2S\le4.001\,(\eps/3)^{9/4}$, and since
$(\eps/3)^{5/4}\le12^{-5/4}<0.0448$ this is at most $0.06\eps$. Altogether
$|F-f|\le\eps/4+\eps/3+0.06\eps<\eps$.

\emph{The program.} Form $Y_0=Y$ by a free combination and
$Y_{i+1}=2Y_i^2-I$ for $0\le i<M$, with $M$ matrix products; then
$Y_i=T_{2^i}(Y)$. Apply $B_d(Y_M)$ to $b$ with $d$ matrix--vector products by
the three-term recurrence, and then $H_n(Y_{M-1}),\dots,H_n(Y_0)$, each of
degree $n$, with $n$ matrix--vector products each. The output is $F(Y)b$, and
$\|F(Y)b-f(Y)b\|\le\max_{y\in[-1,1]}|F(y)-f(y)|\,\|b\|\le\eps\|b\|$ because
$F(Y)-f(Y)$ is a function of the symmetric matrix $Y$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rate}(b) and \cref{thm:powers}(b)]
For the heat kernel take $X=S$ and $\tau=t$, and $Y=I-2A$. By
\cref{lem:distributions} the hypotheses of \cref{thm:fold} hold, and
$f(\cos\theta)=e^{-t\sin^2(\theta/2)}$, so $f(1-2\lambda)=e^{-t\lambda}$ and
$f(Y)=e^{-tA}$. For $M=0$ the truncated Chebyshev series of degree
$\lfloor\Dp(t)\rfloor\le\lceil\Dp(t)\rceil$ from the proof of
\cref{lem:heatdegree} is applied with that many matrix--vector products. For $M\ge1$ the condition
$4^M\le4t/(9\ln(3/\eps))$ is \eqref{eq:nyquist}; take
$d=\lceil\Dp(t)/2^M\rceil$, so that $dm\ge\Dp(t)$ and
$\PP(|S|>dm)\le\eps/4$ as in that proof, and $n=n_M$.

For powers take $X=X_s$, $\tau=s$ and $Y=2P-I$. Then
$f(\cos\theta)=\cos^{2s}(\theta/2)$, so $f(2\lambda-1)=\lambda^s$ and $f(Y)=P^s$.
Take $d=\lceil\sqrt{s\Lg}/2^M\rceil$, so that $\PP(|X_s|>dm)\le\eps/4$ by
\cref{lem:distributions}, and argue as before.

Finally, $n_M\le8\ln(3M/\eps)+2$ because rounding up to an odd integer adds
less than $2$.
\end{proof}

\begin{remark}[Constants and filters]\label{rem:constants}
The filter degree $8\ln(3M/\eps)$ comes from Hoeffding's inequality. The
Chernoff exponent $\frac12\ln\frac43$ of the majority polynomial gives about
$6.95\ln(3M/\eps)$, and minimax filters for the pair of intervals
$[-1,-\frac12]$ and $[\frac12,1]$ need fewer still. The filters at the
levels $i\ll M$ need to separate only small neighborhoods of $\pm1$, which
polynomials of smaller degree can do, so level-dependent degrees would also
reduce the additive term. None of this changes the exponents.
\end{remark}

\begin{remark}[Finite precision]\label{rem:precision}
The theorems assume exact arithmetic. In floating point, a perturbation of
$Y_0$ of relative size $u$ changes $Y_M=T_m(Y_0)$ by up to $m^2u$ near the ends
of the spectrum, since $T_m'(\pm1)=\pm m^2$; under \eqref{eq:nyquist} this
factor is at most $4t/(9\ln(3/\eps))$. We have not analyzed rounding errors,
and the cost statements count arithmetic operations, not running time on
hardware. The dense runs in the companion script \texttt{check.py} ($32\times32$
matrices with prescribed spectra in $[0,1]$, $t=s=2000$, $\eps=10^{-6}$ and
$M\le2$), in double precision, return errors below $\eps$ in every case
tested.
\end{remark}

\section{Consequences}\label{sec:consequences}

\subsection{Half the squarings}

\CorHalf*

\begin{proof}
(a) Since $t\ge9\ln(3/\eps)$, $M^*\ge1$, and by definition
$4^{M^*}\le4t/(9\ln(3/\eps))$, so \cref{thm:rate}(b) applies. From
$2^{M^*}>\frac12\sqrt{4t/(9\ln(3/\eps))}=\sqrt{t/(9\ln(3/\eps))}$ and
$\ln(3/\eps)\le\Lg$,
\[
 \frac{\sqrt{t\Lg}+\Lg}{2^{M^*}}<3\sqrt{\Lg\ln(3/\eps)}+3\Lg\sqrt{\ln(3/\eps)/t}
 \le3\Lg+\Lg=4\Lg ,
\]
using $\ln(3/\eps)/t\le\frac19$. Hence
$\lceil\Dp(t)/2^{M^*}\rceil\le4\Lg+1$, and $n_{M^*}\le8\ln(3M^*/\eps)+2$. The
bound on $M^*$ follows from
$M^*\ge\frac12\log_2\frac{4t}{9\ln(3/\eps)}-1=\frac12\log_2t-\frac12\log_2\ln(3/\eps)-\log_23$.

(b) By \cref{thm:rate}(a), $2^M\ge\Deg(t)/V$, and by \cref{lem:heatdegree},
$\log_2\Deg(t)\ge\frac12\log_2(t\ln(1/\eps))-2$.
\end{proof}

For the same reason, scaling and squaring cannot be repaired by stopping
early. \Cref{prop:squaring} below shows that a program that uses only the
matrix $e^{-TA}$ after its squarings still needs about
$\sqrt{t\ln(1/\eps)/T}$ matrix--vector products.

\subsection{Costs}

\CorCost*

\begin{proof}
Put $L(M)=M\tmm+\max\{1,D/2^M\}\tmv$. Every program in the class considered
costs at least $\min_{M\ge0}L(M)$: an oblivious program has fixed $M$ and $V$
with $V2^M\ge D$ by \cref{thm:rate}(a), and $V\ge1$ because $D\ge1$; an
adaptive program with $n\ge D+1$ uses, on the single instance of
\cref{prop:reduction}, numbers $M$ and $V$ with $V2^M\ge D$. The upper bounds
use the oblivious programs of \cref{thm:rate}(b), which bound both
$C^{\rm obl}_n$ and $C^{\rm ad}_n$.

(i) The program with $M=0$ costs $\lceil D^+\rceil\tmv$. For the lower bound,
$L(0)=D\tmv$, and for $M\ge1$, $L(M)\ge\tmm+\tmv=(\mu+1)\tmv\ge\lceil D^+\rceil\tmv
\ge D\tmv$.

(ii) \emph{Lower bound.} For every $M\ge0$, $L(M)/\tmv\ge h(M)$ with
$h(z)=\mu z+D2^{-z}$. The convex function $h$ is minimized on $\mathbb R$ at
$2^z=D\ln2/\mu$, with value $\mu\log_2(D/\mu)+\mu\log_2(e\ln2)$, and
$\log_2(e\ln2)>0.91$.

\emph{Upper bound.} First, $D\ge2\mu\ge10\Lg$ and $D\le D^+$
(\cref{lem:heatdegree}) give
$\sqrt{t\Lg}\ge9\Lg$, so $\Lg\le t/81$ and $D^+\le\frac{10}9\sqrt{t\Lg}$. Next,
$M_c\ge1$ because $D^+\ge D>\mu$, and $2^{M_c}<2D^+/\mu$, so
$4^{M_c}<4(D^+)^2/\mu^2\le\frac{400}{81}\,t\Lg/\mu^2\le\frac{4t}{9\ln(3/\eps)}$,
where the last step uses $\mu\ge5\Lg\ge\frac{10}3\sqrt{\Lg\ln(3/\eps)}$. Hence
\cref{thm:rate}(b) applies with $M=M_c$: since $2^{M_c}\ge D^+/\mu$, it gives
$V\le\lceil\mu\rceil+M_cn_{M_c}\le\mu+1+M_cn_{M_c}$, and the cost is at most
$M_c\tmm+(\mu+1+M_cn_{M_c})\tmv=(M_c+1)\tmm+(1+M_cn_{M_c})\tmv$. Divide by $\tmm$
and use $M_c\le\log_2(D^+/\mu)+1$.

(iii) With $t=n^{\gamma}$ and $\ln(1/\eps)=O(\log n)$, \eqref{eq:degree} gives
$D=n^{\gamma/2+o(1)}$ and $D^+=n^{\gamma/2+o(1)}$, and for large $n$ the
conditions $t\ge9\ln(3/\eps)$ hold. Every program costs at least
$\min_ML(M)\ge\min\{D\tmv,\tmm\}=n^{\min\{2+\gamma/2,\ \omega\}-o(1)}$. The
program with $M=0$ costs $\lceil D^+\rceil\tmv=n^{2+\gamma/2+o(1)}$, and the
program of \cref{cor:half}(a) costs
$O(\log n)\tmm+O(\log^2n)\tmv=n^{\omega+o(1)}$. For adaptive programs with
$\gamma<2$, $D+1\le n$ for large $n$, so the lower bound applies.
\end{proof}

\subsection{Waves}

\begin{proof}[Proof of \cref{prop:waves}(b)]
Put $\theta_0=t/2^k\in(\frac12,1]$ and let
$c(\lambda)=\sum_{j=0}^r(-1)^j(\theta_0\lambda)^{2j}/(2j)!$, the Taylor
polynomial of $\cos(\theta_0\lambda)$. For $\lambda\in[0,1]$ the remainder is at
most $(\theta_0\lambda)^{2r+2}/(2r+2)!\le\eps/5^k$.

\emph{The program.} Form $B=A^2$ with one product. Write $c$ as a polynomial of
degree $r$ in $B$ and evaluate it by the method of Paterson and
Stockmeyer~\cite{patersonstockmeyer}: with $\sigma=\lceil\sqrt{r+1}\rceil$,
form $B^2,\dots,B^{\sigma}$ with $\sigma-1$ products, split the coefficients into
$\lceil(r+1)/\sigma\rceil\le\sigma$ blocks of length $\sigma$, and combine the
blocks by Horner's rule in $B^{\sigma}$ with at most $\sigma-1$ products. This gives
$C_0=c(A)$. Then form $C_{j+1}=2C_j^2-I$ for $0\le j<k$ with $k$ products, and
output $C_kb$ with one matrix--vector product. The number of matrix products is
at most $1+2(\sigma-1)+k=k+2\sigma-1$.

\emph{The error.} All matrices are polynomials in $A$, so it suffices to
follow one eigenvalue $\lambda$. Let $c_j=c_j(\lambda)$ be the scalar version of
$C_j$, $e_j=|c_j-\cos(2^j\theta_0\lambda)|$, and note
$\cos(2^{j+1}\theta_0\lambda)=2\cos^2(2^j\theta_0\lambda)-1$. Then
$e_{j+1}=2e_j\,|c_j+\cos(2^j\theta_0\lambda)|\le2e_j(2+e_j)$, which is at most
$5e_j$ while $e_j\le\frac12$. Starting from $e_0\le\eps/5^k$ and using
$\eps\le\frac12$, induction gives $e_j\le5^je_0\le\frac12$ for all $j\le k$, and
$e_k\le\eps$. Since $2^k\theta_0=t$, the output is within $\eps\|b\|$ of
$\cos(tA)b$.
\end{proof}

Together with part~(a), a program for waves with $V$ matrix--vector
products needs at least $\log_2(\lfloor t/\pi\rfloor/V)$ matrix products, and
$\lceil\log_2t\rceil+O(\sqrt{\log(t/\eps)})$ suffice with $V=1$. The additive
term is the cost of the Taylor polynomial; it is independent of $t$ up to
the logarithm hidden in $r$.

\subsection{What squaring buys}

\begin{proposition}\label{prop:squaring}
Let $0<\eps\le\frac14$, $t\ge4\ln(1/\eps)$, $\delta=\ln(1/\eps)/t$ and $T>0$.
Every polynomial $q$ with $|q(e^{-T\lambda})-e^{-t\lambda}|\le\eps$ for all
$\lambda\in[0,1]$ satisfies
\[
 \deg q\ \ge\ \frac{\arccosh\frac{1-\eps}{2\eps}}
 {\arccosh\Bigl(1+\dfrac{2(e^{\delta T}-1)}{1-e^{-(1-\delta)T}}\Bigr)} .
\]
If moreover $1\le T\le1/\delta$, then
$\deg q\ge\frac16\sqrt{t\ln(1/\eps)/T}$.
\end{proposition}

\begin{proof}
Put $z=e^{-T\lambda}$, which ranges over $[e^{-T},1]$, and note
$e^{-t\lambda}=z^{t/T}$. For $\lambda\in[\delta,1]$ the target is at most $\eps$,
so $|q(z)|\le2\eps$ for $z\in[e^{-T},e^{-\delta T}]$, while $q(1)\ge1-\eps$. The
increasing affine map of $[e^{-T},e^{-\delta T}]$ onto $[-1,1]$ sends $1$ to
\[
 1+\frac{2(1-e^{-\delta T})}{e^{-\delta T}-e^{-T}}
 =1+\frac{2(e^{\delta T}-1)}{1-e^{-(1-\delta)T}} ,
\]
and \cref{lem:growth} gives the first bound. For the second, $\delta\le\frac14$
and $T\ge1$ give $1-e^{-(1-\delta)T}\ge1-e^{-3/4}>0.527$, and $\delta T\le1$
gives $e^{\delta T}-1\le(e-1)\delta T$ by convexity; so the argument of
$\arccosh$ is $1+v$ with $v\le6.53\,\delta T$. Since $\cosh\sqrt{2v}\ge1+v$,
$\arccosh(1+v)\le\sqrt{2v}\le3.62\sqrt{\delta T}$. With
$\arccosh\frac{1-\eps}{2\eps}\ge0.61\ln\frac1\eps$ from the proof of
\cref{lem:heatdegree}, $\deg q\ge\frac{0.61}{3.62}\sqrt{t\ln(1/\eps)/T}$.
\end{proof}

For $T\to0$ the first bound tends to the bound of \cref{lem:heatdegree}. The
proposition models a program that has computed $e^{-TA}$ exactly and then
uses only this matrix: every further squaring doubles $T$ and lowers the
bound by about $\sqrt2$: for $t=10^6$ and $\eps=10^{-8}$ the companion script
finds successive ratios between $1.4139$ and $1.4165$ for
$T=2^3,\dots,2^{11}$. It is not a
lower bound for all programs; it explains why the fold, which lowers the
degree by a factor two per product, does better.

\subsection{A numerical example}

\Cref{tab:numbers} lists the bounds of \cref{thm:rate} for $t=10^6$ and
$\eps=10^{-8}$, with the constants of the theorem. Matrix--vector products
alone need at most $4549$; four matrix products bring this to $961$. Beyond
$M=4$ the filters dominate with these constants, and the Nyquist condition
stops the ladder at $M^*=7$. In units of $\tmm$ the row with $M$ costs
$M+V/\mu$, and the best row depends on $\mu$. For $\mu\ge4549$ the program
with $M=0$ costs at most one matrix product, and matrix products do not pay.
For $\mu=1000$ the best row is $M=1$, at $3.43$ matrix products; for $\mu=300$
it is $M=3$, at $6.55$; for $\mu=100$ it is $M=4$, at $13.61$. For comparison,
scaling and squaring of a matrix of norm one with Higham's double-precision
threshold uses $\lceil\log_2(10^6/5.37)\rceil=18$ squarings~\cite{higham05},
and about $17$ with a Pad\'e approximant of degree $13$ tuned to
$\eps=10^{-8}$, in addition to the products that evaluate the approximant.

\begin{table}[t]
\centering
\caption{Bounds of \cref{thm:rate} for $t=10^6$ and $\eps=10^{-8}$: series degree
$d=\lceil\Dp(t)/2^M\rceil$, filter degree $n_M$, upper bound $V=d+Mn_M$, and
the lower bound $\lceil\Deg^{\rm low}/2^M\rceil$ with $\Deg^{\rm low}\approx2145.95$
the middle expression of \eqref{eq:degree}, rounded up. The true degree
$\Deg(t)$ lies between $2146$ and $\lfloor\Dp(t)\rfloor=4548$.}
\label{tab:numbers}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$M$ & $d$ & $n_M$ & $V$ (upper) & $V$ (lower)\\
\midrule
0 & 4549 & -- & 4549 & 2146\\
1 & 2275 & 157 & 2432 & 1073\\
2 & 1138 & 163 & 1464 & 537\\
3 & 569 & 165 & 1064 & 269\\
4 & 285 & 169 & 961 & 135\\
5 & 143 & 171 & 998 & 68\\
6 & 72 & 171 & 1098 & 34\\
7 & 36 & 173 & 1247 & 17\\
\bottomrule
\end{tabular}
\end{table}

\section{Concluding Remarks and Open Problems}\label{sec:open}

Degree accounting says that a matrix product is worth at most a factor two in
matrix--vector products. For linear systems~\cite{li27} and for the heat
kernel this bound is attained up to lower-order additive terms, by an exact
factorization in one case and by sampling and image rejection in the other,
and for waves it is attained by squaring. The number of products needed with
polylogarithmically many matrix--vector products is, in each case, the binary
logarithm of the approximate degree, up to an additive $O(\log\log(t/\eps))$
for the heat kernel and $O(\sqrt{\log(t/\eps)})$ for waves.

\begin{openproblem}[Matrix output]\label{op:matrix}
How many matrix products does an $\eps$-approximation of the matrix
$e^{-tA}$ itself require? Degree accounting gives
$\log_2\Deg(t)=\frac12\log_2t+O(\log\log(1/\eps))$, and scaling and squaring
gives $\log_2t+O(\sqrt{\log(1/\eps)})$. The fold ladder does not help as it
stands: each filter must be multiplied into the output, which costs at least
one product per level. Is scaling and squaring optimal for the matrix
exponential?
\end{openproblem}

\begin{openproblem}[The additive term]\label{op:additive}
At $M=\frac12\log_2t-O(\log\log(1/\eps))$ the fold ladder uses
$O(\log t\cdot\log(\log t/\eps))$ matrix--vector products, while degree
accounting only requires $O(\log(1/\eps))$. Can the filters be shared between
levels, or is there a lower bound beyond degree for programs with few
matrix--vector products?
\end{openproblem}

\begin{openproblem}[Which functions fold]\label{op:fold}
Call $f$ \emph{foldable} if $V=O(D_\eps(f)/2^M)+\polylog(D_\eps(f)/\eps)$
is achievable for every $M$ with $2^M\le D_\eps(f)^{1-o(1)}$. The heat kernel
and random-walk powers are foldable (for $\log(1/\eps)=D_\eps(f)^{o(1)}$), and
so is the Chebyshev residual polynomial of~\cite{li27}, by exact
factorization. Most polynomials are not: a program with $M$ matrix products
and $V$ matrix--vector products has $O((M+V)^2)$ free coefficients, as in the
counting argument of Paterson and Stockmeyer~\cite{patersonstockmeyer}.
Characterize foldable functions. Some reduce to the heat kernel: a Gaussian
$e^{-t(A-\lambda_0I)^2}$ is the heat kernel of $(A-\lambda_0I)^2$, which costs
one product. Functions with singularities in $[0,1]$ are a natural test.
\end{openproblem}

\begin{openproblem}[Beyond symmetric matrices]\label{op:nonsym}
For nonnormal $A$ with numerical range in a sector, Chebyshev polynomials
are replaced by Faber polynomials, which do not compose exactly. Does an
exchange rate of $2^M$ survive?
\end{openproblem}

The model forbids divisions. With them, a rational approximation of degree
$O(\log(1/\eps))$ computes $e^{-tA}b$ with one inversion, independently of
$t$~\cite{osv}, so the factor $\log(t/\mu)$ in \cref{cor:cost} is the price of
working without division, exactly as for linear systems.


\end{document}